\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.25in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\cs}{\operatorname{cs}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\spinc}{\mathfrak{s}}

\begin{document}

\title[Spherical space forms in K3]{Spherical space forms in K3:\\
an instanton parity argument}
\date{15 November 2026}

\author{P. B. Kronheimer}
\author{T. S. Mrowka}

\begin{abstract}
Let $R$ be a connected subdiagram of the Dynkin diagram $E_8$, and let
$Y_R$ be the spherical three-manifold which bounds the corresponding
plumbing of $(-2)$-spheres. We show that if a negative-definite
four-manifold $N$ with $H_1(N;\Z)=0$ and oriented boundary $Y_R$ is
embedded in the K3 surface, then the intersection form of $N$ is the
negative-definite root lattice $-R$. As a consequence, the traces of
$-2$ and $-4$ surgery on the left-handed trefoil do not embed in K3.
Heegaard Floer correction terms and the theory of lattices reduce the
theorem to the exclusion of one smaller lattice for each of $R=D_5$,
$D_6$, $D_7$ and $E_7$. In these cases, stretching the K3 surface along
$Y_R$ exhibits a zero-dimensional moduli space of instantons as the zero
set of a section of a real two-plane bundle over a compact surface. The
quaternionic nature of the linearized anti-self-duality equations on K3
shows that the Euler number of this bundle is even, while the
corresponding Donaldson invariant is odd.
\end{abstract}

\maketitle

\section*{Foreword}\label{foreword:section}

With the exception of this foreword, the present paper is entirely AI-generated,
in response to prompts provided by the human authors. The mathematics was produced by
GPT-6 Astra, and the paper was redrafted by Claude Fable 5.2. The main result is
Theorem~\ref{thm:main}. A particular case states that the 4-manifold $N$ obtained by
adding a 2-handle to the 4-ball along a left-handed trefoil with framing $-2$ cannot
be smoothly embedded in a $K3$ surface. (See Corollary~\ref{cor:trace}.)

These results arose from prompts motivated by a question which the authors learned of
from Anubhav Mukherjee. Let $S$ be the standard 3-sphere in the neck of the connected
sum $K3 \# K3$. Does the connected sum contain any sphere different from $S$? Here
one can interpret different as up to isotopy; or one can ask whether $\pm[S]$ is the
only non-zero class in $\pi_{3}$ that is represented by an embedding. In the latter
version, the question is closely related to the question of whether a diffeomorphism
of $K3 \# K3$ can ``mix'' the homology of the two summands. The clearest strategy to
construct such a mixing diffeomorphism starts with a hypothetical embedded $2$-sphere $\Sigma$ in
$K3\# K3$ with $\Sigma \cdot \Sigma = -2$ such that the class $[\Sigma] \in
H_{2}(K3)\oplus H_{2}(K3)$ has non-zero projection onto both sides. Then
reflection in $[\Sigma]$ arises from a diffeomorphism of $K3\# K3$ which
does not preserve the direct sum decomposition. (Indeed, if
$[\Sigma]$ is the sum of two such \emph{primitive} classes, then it turns out that
this would
imply that the diffeomorphism group of $K3 \# K3$ acts by the full isometry group of the homology
latttice.) To try and construct such a 2-sphere, one might start with a cuspidal elliptic fiber on
one side, and seek on the other side an embedded disk with relative self-intersection
number $-2$ and boundary a trefoil in the 3-sphere $S$. Tubing the trefoil in $S$ to the
cusp gives the sought-after 2-sphere. But finding the disk in
punctured $K3$ is equivalent to embedding the 4-dimensional handlebody $N$  mentioned
above, which Corollary~\ref{cor:trace} says cannot be done. Of course, only the simplest construction of such a
sphere is ruled out by this argument, because the hypothetical sphere $\Sigma$ might
meet $S$ in an arbitrary knot or link instead of the trefoil.

ChatGPT proved the corollary first, for the case of the $-2$ framed left-handed
trefoil. It began by giving an argument conditional on the
superconformal simple type conjecture \cite{MMP, FL}. If $N$ embeds in
$K3$, then the
manifold obtained by replacing this piece with an $E_{7}$ plumbing is a manifold
whose Seiberg-Witten invariants can be computed sufficiently to obtain a
contradiction to that conjecture. The AI then found an unconditional
proof using Donaldson invariants, which is the one
presented here.

In outline, here is the proof by contradiction as it applies to a hypothetical
embedding of $N = X_{-2}(T_{-})$ in $K3$. With a suitable $\mathrm{SO}(3)$ bundle on $K3$,
one obtains a zero-dimensional ASD moduli space, and the Donaldson invariant is known
to be $\pm 1$. On the other hand, stretching the metric along $\partial N$ leads to
a gluing description which presents the moduli space as the zero set of a section of
an obstruction bundle $L\to M$, where $L$ has real rank $2$ and $M$ is a compact,
oriented $2$-manifold. This describes the Donaldson invariant as the
Euler class $\langle e(L) , [M] \rangle$.
However, $[L] - [TM]$ has an interpretation as the element of $KO(M)$ arising from the index
of the ASD deformation complex. The quaternionic structure of the tangent bundle of
$K3$ implies that this element is even, and it follows that the Donaldson invariant
of $K3$, computed as $\langle e(L) , [M] \rangle$, is even, which contradicts the
known result.

The justification of the required gluing result in section 5 of the paper is
verbose.  The AI initially found no suitable models
for the required analytic steps in the literature. The human authors pointed to the
cited papers of Taubes, which provided both the overall strategy for the gluing
theorem and the analytic details. With this background, GPT-6 wrote a gluing argument
which was later condensed by Fable.

After completing the proof of the corollary, the generalization given in
Theorem~\ref{thm:main}
was suggested by the authors, as something that might follow from similar arguments. As noted in
the paper, the instanton parity argument is needed only in the cases $D_{5}$,
$D_{6}$, $D_{7}$ and $E_{7}$, to rule out the  lattices $\langle -4 \rangle$,
$-(A_{1} \oplus A_{1})$, $-A_{3}$ and $-A_{1}$ respectively.

 The above corollary and the parity argument in its proof are both new to the authors.
Distributing the preprint in this form, the authors would be glad to hear from others
if these results are known.

\subsection*{Acknowledgements.} The work of the first author was
supported by NSF grant
DMS-2304877. Both
authors were supported by Simons Foundation Awards \#994330 and \#14760-09,
\emph{Simons Collaboration on New Structures in Low-Dimensional
Topology}.
\clearpage

\section{Introduction}\label{sec:intro}

Let $R$ be a Dynkin diagram of type $A$, $D$ or $E$. We use the same
letter for the corresponding root lattice, which we take to be positive
definite. Let $P_R$ be the four-manifold obtained by plumbing disk
bundles of Euler number $-2$ over the two-sphere according to the
diagram $R$, so that the intersection form of $P_R$ is $-R$, and let
$Y_R=\partial P_R$ be its oriented boundary. Thus $Y_R$ is the quotient
of $S^3$ by a finite subgroup of $SU(2)$. This paper is concerned with
embeddings of the manifolds $Y_R$ in the K3 surface. Our main result is
the following.

\begin{theorem}\label{thm:main}
Let $R$ be a connected subdiagram of the Dynkin diagram $E_8$, and let
$N$ be a compact, connected, codimension-zero submanifold of the K3
surface whose oriented boundary is $Y_R$. Suppose that $N$ is negative
definite and that $H_1(N;\Z)=0$. Then the intersection form of $N$ is
isomorphic to $-R$.
\end{theorem}

The diagrams $R$ to which the theorem applies are $A_n$ for $1\le n\le
7$, $D_n$ for $4\le n\le 7$, and $E_6$, $E_7$ and $E_8$. With the
hypotheses of the theorem, the group $H_2(N;\Z)$ is free and
$H_3(N;\Z)$ is zero (Proposition~\ref{prop:reduction}), so $N$ has the
same integral homology as the plumbing $P_R$.

In three cases, the conditions which the theorem imposes on $N$ do not
need to be assumed. If $R$ is $E_7$, $D_5$ or $D_7$, and $Y_R$ is
embedded in the K3 surface in any manner, then it divides the K3 surface
into two pieces, and one of the two is negative definite, has oriented
boundary $Y_R$, and has vanishing first homology. Theorem~\ref{thm:main}
applies to that piece, whose intersection form is therefore $-R$. See
Theorems~\ref{thm:octahedral} and~\ref{thm:dihedral}.

For a knot $K\subset S^3$ and an integer $m$, let $X_m(K)$ denote the
trace of $m$-surgery on $K$: the four-manifold obtained by attaching a
two-handle to the four-ball along $K$ with framing $m$.

\begin{corollary}\label{cor:trace}
Let $K$ be the left-handed trefoil. Then the trace $X_{-2}(K)$ does not
admit an orientation-preserving smooth embedding in the K3 surface. The
same is true of $X_{-4}(K)$.
\end{corollary}

\begin{proof}
As oriented manifolds, the boundary of $X_{-2}(K)$ is $Y_{E_7}$
\cite[Lemma~1.2]{DLME}, and the boundary of $X_{-4}(K)$ is $Y_{D_5}$
\cite{Moser}. The traces are simply connected, and their intersection
forms are $\langle-2\rangle$ and $\langle-4\rangle$ respectively, rather
than $-E_7$ and $-D_5$.
\end{proof}

\subsection*{Outline of the proof}

The first part of the proof of Theorem~\ref{thm:main} uses Heegaard
Floer correction terms and the theory of lattices. The manifold $N$ is
spin, so the inequality of Ozsv\'ath and Szab\'o \cite{OS} bounds
$b_2(N)$ in terms of the correction terms of $Y_R$, and also determines
$b_2(N)$ modulo~$8$. The classification of even definite lattices of
small rank and determinant then shows that the intersection form of $N$
is $-R$ when $R$ is $D_4$, $E_6$ or $E_8$. The same holds for $R=A_n$,
by an argument which also uses Donaldson's diagonalization theorem. In
the four remaining cases, there is one possibility for the intersection
form other than $-R$:
\begin{equation}\label{eq:four-cases}
\begin{tabular}{c|cccc}
 $R$ & $E_7$ & $D_5$ & $D_6$ & $D_7$\\ \hline
 \rule{0pt}{2.6ex}other possibility for $Q_N$ & $\langle-2\rangle$ &
 $\langle-4\rangle$ & $-(A_1\oplus A_1)$ & $-A_3$
\end{tabular}
\end{equation}

To exclude these four possibilities we use instantons. Consider the case
$R=E_7$, and suppose that a K3 surface $X$ is decomposed as $N\cup_Y C$,
where $Y=Y_{E_7}$ and $N$ has intersection form $\langle-2\rangle$. Let
$P\to X$ be an $SO(3)$ bundle with $p_1(P)=-6$ whose second
Stiefel--Whitney class is non-zero on the generator of $H_2(N)$. The
moduli space of anti-self-dual connections in $P$ has formal dimension
zero, and the corresponding Donaldson invariant, which counts the points
of this moduli space with signs, is $\pm1$. We examine the moduli space
as the metric on $X$ is stretched along $Y$. On the manifold $N$ with a
cylindrical end attached, the bundle $P$ carries a reducible
anti-self-dual connection $A_0$ of action $1/8$, asymptotic to a
reducible flat connection $\alpha$ on $Y$. A dimension count shows that,
when the neck is long, every anti-self-dual connection in $P$ is close
to $A_0$ on $N$, and on $C$ is close to a point of a moduli space $M$ of
instantons asymptotic to $\alpha$, where $M$ is a compact two-manifold.
The connection $A_0$, however, belongs to a moduli space of formal
dimension $-3$. Its stabilizer is a circle and, however the equations
are perturbed, the cohomology group $H^2_{A_0}$ of its deformation
complex is not zero: it is a copy of $\C$ on which the stabilizer acts
with weight one. In this situation, gluing theory describes the
moduli space on $X$ not as a copy of $M$ but as the zero set of a
section of a real two-plane bundle $E\to M$, the bundle of obstruction
spaces. The Donaldson invariant is therefore equal, modulo~$2$, to the
Euler number of $E$.

The proof is completed by showing that this Euler number is even. The
gluing construction provides a family of connections on $X$ parametrized
by $M$, and the index of the family of linearized operators
$d_A^*\oplus d_A^+$ is the element $[TM]-[E]$ of $KO(M)$. For a
hyperk\"ahler metric on $X$, the operator $d_A^*\oplus d_A^+$ can be
identified with a Dirac operator coupled to the real vector bundle $\ad
P$, and so commutes with a quaternionic structure. The index of any
family of such operators therefore lies in the image of $KSp\to KO$, and
in particular its second Stiefel--Whitney class is zero. It follows that
$w_2(E)=w_2(TM)$, so the Euler number of $E$ has the same parity as the
Euler number of the surface $M$, which is even.

The cases $R=D_5$, $D_6$ and $D_7$ are dealt with in the same way, and
differ only in the numerical data.

The method of gluing in the presence of an obstruction goes back to
Taubes \cite{TauIndef} and Donaldson \cite{Don86}, and is a standard
part of the theory \cite{Don,DK}. Obstructed gluing at a reducible
connection, for cobordisms between rational homology spheres, is
studied in \cite[Section~5]{DME}. We have collected
the analysis in Section~\ref{sec:analytic}, and the reader who is
willing to take Proposition~\ref{prop:gluing} on trust can omit that
section.

\subsection*{Organization}

Sections~\ref{sec:lattice}--\ref{sec:parity} deal with the case $R=E_7$.
Section~\ref{sec:lattice} contains the lattice-theoretic part of the
argument, Section~\ref{sec:moduli} describes the moduli spaces on the
two pieces, and Section~\ref{sec:parity} contains the parity argument.
The transversality and gluing results on which these depend are proved
in Section~\ref{sec:analytic}. The cases $R=D_5$, $D_6$ and $D_7$ are
treated in Section~\ref{sec:dihedral}, and the remaining cases in
Section~\ref{sec:ade}, where the proof of Theorem~\ref{thm:main} is
completed.

\section{The case \texorpdfstring{$R=E_7$}{R=E7}: constraints on the
lattice}\label{sec:lattice}

In this section and the next two, $Y$ denotes the manifold $Y_{E_7}$. It
is the quotient of $S^3$ by the binary octahedral group $O^*$, a group
of order $48$ whose abelianization is $\Z/2$. For this manifold we prove
a statement which is a little stronger than Theorem~\ref{thm:main}, in
that the hypotheses on $N$ become conclusions.

\begin{theorem}\label{thm:octahedral}
Suppose that $Y=Y_{E_7}$ is smoothly embedded in a K3 surface $X$. Then
$Y$ separates $X$ into two pieces,
\[
 X=W\cup_Y C,
\]
where $W$ has oriented boundary $Y$ and is negative definite. The groups
$H_1(W;\Z)$ and $H_1(C;\Z)$ are zero, and the intersection form of $W$
is isomorphic to $-E_7$. In particular, $b^+(C)=3$ and $b^-(C)=12$.
\end{theorem}

The proof occupies this section and the next three. Here we prove the
following.

\begin{proposition}\label{prop:alternatives}
In the situation of Theorem~\ref{thm:octahedral}, one of the two pieces,
$W$, is negative definite and has oriented boundary $Y$. The groups
$H_1(W;\Z)$ and $H_1(C;\Z)$ are zero, and the intersection form $Q_W$ is
isomorphic either to $-E_7$ or to $\langle-2\rangle$.
\end{proposition}

\begin{proof}
Since $H_3(X;\Z)=0$, the submanifold $Y$ separates $X$ into two pieces.
Let $V$ denote either of them. In the Mayer--Vietoris sequence, the
groups $H_2(Y;\Z)$ and $H_1(X;\Z)$ are zero, so $H_2(V;\Z)$ injects into
$H_2(X;\Z)$ and is therefore free, while $H_1(V;\Z)$ is a quotient of
$H_1(Y;\Z)$ and is therefore finite. The exact sequence of the pair
$(V,Y)$ and Poincar\'e--Lefschetz duality then give
\begin{equation}\label{eq:det}
 |H_1(Y;\Z)|=|\det Q_V|\,|H_1(V;\Z)|^2.
\end{equation}
The left-hand side is $2$, so $H_1(V;\Z)=0$ and $|\det Q_V|=2$. The form
$Q_V$ is even, because $X$ is spin.

The manifold $Y$ is an $L$-space and $X$ is symplectic, so one of the
two pieces has $b^+=0$ \cite[Theorem~1.2]{Muk}. (If $b^+$ were positive
on both sides, then the Ozsv\'ath--Szab\'o invariants of $X$ would
factor through $HF_{\mathrm{red}}(Y)=0$, and they would vanish, which
they do not for a symplectic manifold.) We call this piece $W$. It is
negative definite, because $Q_W$ is non-degenerate. To see which way the
boundary of $W$ is oriented, we use the correction terms of $Y$. There
are two spin$^c$ structures on $Y$, both of them spin, and their
correction terms are
\begin{equation}\label{eq:dterms}
 d(Y,\spinc)=7/4\quad\text{and}\quad 1/4.
\end{equation}
See \cite[Lemma~1.2]{DLME}, where the values are given for $-Y$. If $V$
is a negative-definite spin manifold whose boundary is a rational
homology sphere, and $\spinc$ is the spin structure which the boundary
inherits, then
\[
 b_2(V)\le 4\,d(\partial V,\spinc)
\]
by \cite[Theorem~9.6]{OS}. Since both correction terms of $-Y$ are
negative, the oriented boundary of $W$ is $Y$ and not $-Y$, and the rank
$r=b_2(W)$ is at most $7$. It is at least $1$, because $|\det Q_W|=2$.

Let $L$ be the lattice $-Q_W$, which is even and positive definite, of
determinant $2$. Its discriminant group has one non-zero element, on
which the discriminant quadratic form takes a value $q$ which is either
$1/2$ or $3/2$ modulo~$2$. The Milgram formula \cite[Appendix~4]{MH}
gives
\[
 e^{2\pi i r/8}=\frac{1+e^{\pi i q}}{\sqrt2},
\]
so $r\equiv1\pmod 8$ if $q=1/2$, and $r\equiv 7\pmod 8$ if $q=3/2$. So
either $r=1$, in which case $L=\langle2\rangle$, or $r=7$ and $q=3/2$.
In the second case, the lattice $L\oplus A_1$ has an even unimodular
overlattice of index $2$. This overlattice is positive definite of rank
$8$, and is therefore isomorphic to $E_8$ \cite[Chapter~V]{Serre}. In
it, $L$ is the orthogonal complement of a root, so $L$ is isomorphic to
$E_7$.
\end{proof}

To prove Theorem~\ref{thm:octahedral}, it remains to show that $Q_W$
cannot be $\langle-2\rangle$.

\section{The moduli spaces when \texorpdfstring{$N$}{N} has rank
one}\label{sec:moduli}

We suppose from now on that the second alternative in
Proposition~\ref{prop:alternatives} occurs, and we write $N$ for $W$.
So $X$ is a K3 surface, decomposed as
\[
 X=N\cup_Y C,\qquad Q_N\cong\langle-2\rangle,
\]
and our aim is to derive a contradiction. By
Proposition~\ref{prop:alternatives}, the first homology groups of $N$
and $C$ are zero. The group $H_2(N;\Z)$ is generated by a class $x$ with
$x\cdot x=-2$, and we have
\begin{equation}\label{eq:chisig}
 \chi(N)+\sigma(N)=1,\qquad
 b^+(C)=3,\quad b^-(C)=18,\qquad \chi(C)+\sigma(C)=7.
\end{equation}
The class $x$ is primitive in $H_2(X;\Z)$, because the intersection form
of $X$ is even.

\subsection{The bundle}

Since $x$ is primitive and has square $-2$, there is an automorphism of
the lattice $H_2(X;\Z)$ which carries $x$ to $e-f$, where $e$ and $f$
are the standard basis of a hyperbolic summand
\cite[Proposition~3.3(i)]{GHS}. Let $e'$ and $f'$ be the standard basis
of a second hyperbolic summand, orthogonal to the first, and let $w\in
H^2(X;\Z)$ be the class dual to $f+e'-3f'$. Then
\begin{equation}\label{eq:w}
 w[x]=1,\qquad w^2=-6.
\end{equation}
Let $\mathcal{E}\to X$ be the $U(2)$ bundle with $c_1(\mathcal{E})=w$
and $c_2(\mathcal{E})=0$, and let $P=\ad(\mathcal{E})$ be the associated
$SO(3)$ bundle, so that
\[
 w_2(P)=w \bmod 2,\qquad p_1(P)[X]=-6.
\]
We adopt the usual conventions for such bundles, as in \cite{KM}: we
consider connections $A$ in $P$, and the gauge group $\G$ consists of
the automorphisms of $\mathcal{E}$ of determinant one, so that an
irreducible connection has stabilizer $\{\pm1\}$ in $\G$. We write
$\kappa$ for the action of a connection, normalized so that
$\kappa=-p_1(P)/4$ on a closed manifold. For the bundle $P$ we have
$\kappa=3/2$, and the moduli space $M(X,P)$ of anti-self-dual
connections has formal dimension
\[
 8\kappa-3\bigl(1+b^+(X)\bigr)=0.
\]
The corresponding Donaldson invariant, which counts the points of a
regular moduli space $M(X,P)$ with signs, is
\begin{equation}\label{eq:odd}
 D_X^w(1)=\pm1.
\end{equation}
This is the standard calculation for the K3 surface
\cite[Proposition~7.13]{KM}. We shall use only the fact that the number
of points is odd.

\subsection{Flat connections on \texorpdfstring{$Y$}{Y}}

The restriction of $w$ to $N$ is the generator $z$ of $H^2(N;\Z)\cong\Z$
with $z[x]=1$, and its restriction to $Y$ is the non-zero element of
$H^2(Y;\Z)=\Z/2$. The flat connections in $P|_Y$, modulo gauge
transformations of determinant one, therefore correspond to the
conjugacy classes of homomorphisms $\pi_1(Y)=O^*\to U(2)$ whose
determinant is the non-trivial character $\epsilon\colon
O^*\to\{\pm1\}$.

\begin{lemma}\label{lem:flat}
\textup{(a)} There are two such conjugacy classes. They are represented
by $\alpha=1\oplus\epsilon$ and by $\beta$, the pull-back of the
irreducible two-dimensional representation of the symmetric group $S_3$
by the quotient maps $O^*\to S_4\to S_3$.

\textup{(b)} The rho-invariants of the corresponding flat connections in
$P|_Y$ are
\[
 \rho_Y(\alpha)=-4,\qquad\rho_Y(\beta)=-\frac{17}{3}.
\]

\textup{(c)} Their Chern--Simons invariants satisfy
\[
 \cs(\beta)-\cs(\alpha)=-\frac13\pmod\Z.
\]
\end{lemma}

Here $\rho_Y(\gamma)$ is the Atiyah--Patodi--Singer rho-invariant of the
flat bundle $\ad\gamma$, and $\cs$ is the Chern--Simons invariant with
values in $\R/\Z$. Our sign conventions for both are fixed by the way
they enter the formulae \eqref{eq:aps} and \eqref{eq:residues} below.
The proof of the lemma is a calculation with the character table of
$O^*$, and is given in Section~\ref{subsec:boundary}.

The flat connection $\alpha$ is reducible: because the characters $1$
and $\epsilon$ are distinct, its stabilizer in $\G/\{\pm1\}$ is a
circle. The flat connection $\beta$ is irreducible. Both are
non-degenerate, in that
\[
 H^1(Y;\ad\alpha)=H^1(Y;\ad\beta)=0,
\]
because $\pi_1(Y)$ is finite. We write $h_\gamma$ for the dimension of
the stabilizer of $\gamma$, so $h_\alpha=1$ and $h_\beta=0$.

\begin{remark}\label{rem:O2}
The holonomy group of the $SO(3)$ connection $\ad\alpha$ has order two,
so its centralizer in $SO(3)$ is a copy of $O(2)$. The elements in the
non-identity component of $O(2)$ are automorphisms of $P|_Y$ which do
not lift to automorphisms of $\mathcal{E}|_Y$ of determinant one, and
they play no role in what follows.
\end{remark}

\subsection{Moduli spaces on \texorpdfstring{$N$}{N} and
\texorpdfstring{$C$}{C}}\label{subsec:moduli}

Let $N^+$ and $C^+$ be the manifolds obtained from $N$ and $C$ by
attaching cylindrical ends $[0,\infty)\times Y$ and $(-\infty,0]\times
Y$, with metrics which are products on the ends. For $T>0$, let $X_T$ be
the Riemannian manifold
\[
 X_T=N\cup\bigl([-T,T]\times Y\bigr)\cup C,
\]
which is a copy of $X$ containing a neck of length $2T$.

Let $V$ be either $N$ or $C$, and let $\gamma$ be either $\alpha$ or
$\beta$. We write $M_\kappa(V,\gamma)$ for the moduli space of
anti-self-dual connections in $P$ on $V^+$ which are asymptotic to
$\gamma$ on the end and have action $\kappa$. By the
Atiyah--Patodi--Singer index theorem, the formal dimension of this
moduli space is
\begin{equation}\label{eq:aps}
 d=8\kappa-\frac32\bigl(\chi(V)+\sigma(V)\bigr)-\frac12h_\gamma
 +\frac12\rho_{\partial V}(\gamma),
\end{equation}
where $\rho_{\partial N}=\rho_Y$ and $\rho_{\partial C}=-\rho_Y$.

On $M_\kappa(V,\gamma)$, the action $\kappa$ is determined modulo $\Z$
by $\gamma$. To find these residues, we consider reducible connections
on $N$. A reduction of $P|_N$ to the circle has the form $P=\R\oplus L$,
where $L$ is a complex line bundle with $c_1(L)\equiv w\pmod2$, so that
$c_1(L)=kz$ with $k$ odd. Because $b^+(N)=0$ and $H_1(N;\Z)=0$, each
such line bundle carries an anti-self-dual connection on $N^+$ with
curvature in $L^2$, unique up to gauge. Since $z^2=-1/2$, the
corresponding connection in $P$ has action
\[
 \kappa=-\tfrac14c_1(L)^2=k^2/8.
\]
The reductions for $k$ and $-k$ give the same connection in $P$. So the
reducible anti-self-dual connections on $N^+$ have action $1/8$, $9/8$,
$25/8$ and so on, and there is one of each. We write $A_0$ for the
reducible connection with action $1/8$. The limit of $A_0$ on the end is
$\alpha$, because $\alpha$ is the only reducible flat connection. So
$\kappa\equiv1/8$ on $M_\kappa(N,\alpha)$, and from
Lemma~\ref{lem:flat}(c) we obtain
\begin{equation}\label{eq:residues}
 \kappa\equiv\frac18\ \text{ on } M_\kappa(N,\alpha),
 \qquad
 \kappa\equiv\frac18-\frac13=\frac{19}{24}\ \text{ on }
 M_\kappa(N,\beta)
 \pmod\Z.
\end{equation}
The residues on $C$ are obtained by subtracting these from $3/2$. In the
following table we list the pairs of non-negative values $\kappa_N$ and
$\kappa_C$ allowed by \eqref{eq:residues} with $\kappa_N+\kappa_C=3/2$,
together with the formal dimensions $d_N$ and $d_C$ of
$M_{\kappa_N}(N,\gamma)$ and $M_{\kappa_C}(C,\gamma)$ given by
\eqref{eq:aps}, \eqref{eq:chisig} and Lemma~\ref{lem:flat}(b).
\begin{equation}\label{eq:table}
\begin{array}{c|rr|rr}
\gamma&\kappa_N&d_N&\kappa_C&d_C\\\hline
\rule{0pt}{2.6ex}\alpha&1/8&-3&11/8&2\\
\alpha&9/8&5&3/8&-6\\
\beta&19/24&2&17/24&-2
\end{array}
\end{equation}
In each row, $d_N+d_C+h_\gamma$ is zero, as it must be because $M(X,P)$
has formal dimension zero.

The connection $A_0$ belongs to a moduli space of formal dimension $-3$.
Its deformation complex decomposes according to the decomposition $\ad
P=\R\oplus L$. The summand with coefficients in $\R$ has $H^0=\R$, the
Lie algebra of the stabilizer of $A_0$, and its other cohomology groups
are zero because $b_1(N)$ and $b^+(N)$ are zero. The summand with
coefficients in $L$ is a complex of complex vector spaces, with $H^0=0$,
and its index is $-1$. So $H^2_{A_0}$ has complex dimension at least
one, with equality if and only if $H^1_{A_0}=0$.

In the next proposition, the moduli spaces are defined using
perturbations of the anti-self-duality equations on $N^+$ and $C^+$,
which are of the type described in Section~\ref{subsec:perturb} and are
supported in compact subsets of the interiors of $N$ and $C$. The same
perturbations are used on $X_T$ to define $M(X_T,P)$. Perturbing the
equations does not affect the formal dimensions or the residues of
$\kappa$. If the perturbations are small, then there is still exactly
one reducible solution on $N^+$ with action $1/8$, and we continue to
call it $A_0$.

\begin{proposition}\label{prop:moduli}
The perturbations can be chosen so that the following hold.
\begin{enumerate}
\item[\textup{(a)}] The moduli space $M_{1/8}(N,\alpha)$ consists of the
single point $[A_0]$. The cohomology group $H^1_{A_0}$ is zero, and
$H^2_{A_0}$ is isomorphic to $\C$, with the stabilizer of $A_0$ acting
with weight one.
\item[\textup{(b)}] The moduli spaces $M_{3/8}(C,\alpha)$ and
$M_{17/24}(C,\beta)$ are empty. The moduli space
\[
 M=M_{11/8}(C,\alpha)
\]
is a compact smooth two-manifold. It consists of irreducible
connections $B$ with $H^2_B=0$.
\item[\textup{(c)}] Let $T_i$ be a sequence tending to infinity, and let
$[A_i]$ belong to $M(X_{T_i},P)$. Then, after passing to a subsequence,
there is a point $[B]$ in $M$ such that the connections $A_i$ converge
to $A_0$ on compact subsets of $N^+$ and to $B$ on compact subsets of
$C^+$. No action is lost in the limit: $\kappa(A_0)+\kappa(B)=3/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
In Section~\ref{subsec:perturb} we show that the perturbations can be
chosen so that the following hold. First, the connection $A_0$ has
$H^1_{A_0}=0$ and $H^2_{A_0}\cong\C$, and the irreducible parts of the
moduli spaces on $N^+$ are regular (Lemma~\ref{lem:normal}). Second,
the moduli spaces on $C^+$ with $\kappa\le 3/2$ contain no reducibles
and are regular (Lemma~\ref{lem:complement}). Third, the action of every
solution on $N^+$ or $C^+$ is greater than $-5/24$; since the residues
of $\kappa$ are $1/8$ and $19/24$ on $N$, and $3/8$ and $17/24$ on $C$,
the action is then non-negative.

A regular moduli space of negative formal dimension is empty. So the
irreducible part of $M_{1/8}(N,\alpha)$ is empty, which proves
\textup{(a)}, and the two moduli spaces on $C^+$ in the second and third
rows of \eqref{eq:table} are empty also. The moduli space $M$ is a
smooth two-manifold. To see that it is compact, recall that a sequence
in $M$ has a subsequence which converges weakly to a point of some
$M_{\kappa'}(C,\gamma)$ with $\kappa'\le11/8$. If $\kappa'$ is less than
$11/8$, then the difference is accounted for by bubbles, each of which
carries action at least $1$, and by anti-self-dual connections on the
cylinder $\R\times Y$. The only possibilities allowed by the residues
are $M_{3/8}(C,\alpha)$ and $M_{17/24}(C,\beta)$, and these are empty.

The proof of \textup{(c)} is similar. A sequence $[A_i]$ as in
\textup{(c)} has a subsequence which converges weakly to a pair of
solutions on $N^+$ and $C^+$, belonging to moduli spaces
$M_{\kappa_N}(N,\gamma)$ and $M_{\kappa_C}(C,\gamma')$, where $\kappa_N$
and $\kappa_C$ are non-negative and $\kappa_N+\kappa_C\le3/2$. Equality
holds only if there are no bubbles and no action is lost in the neck, in
which case $\gamma=\gamma'$. Among the moduli spaces on $C^+$ with
$\kappa_C\le 3/2$, only $M$ can be non-empty. So $\kappa_C=11/8$ and
$\kappa_N\le1/8$. Since $\kappa_N$ is non-negative and congruent to
$1/8$ or $19/24$ modulo $\Z$, it is equal to $1/8$, the limiting flat
connection is $\alpha$, and no action is lost. By \textup{(a)}, the
limit on $N^+$ is $A_0$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:flat}}\label{subsec:boundary}

We refer to \cite[Appendix~A.4]{Helle} for the character table of $O^*$.
The group has three irreducible two-dimensional representations: the
defining representation $Q$ of $O^*\subset SU(2)$, the tensor product
$Q\otimes\epsilon$, and $\beta$. The first two have determinant $1$,
and $\beta$ has determinant $\epsilon$. A reducible representation with
determinant $\epsilon$ is the sum of two characters whose product is
$\epsilon$, and so is $1\oplus\epsilon$. This proves \textup{(a)}.

For \textup{(b)}, let $\pm\theta_g$ be the arguments of the eigenvalues
of $g\in O^*$ in the representation $Q$. With $Y$ oriented as the
boundary of the negative-definite plumbing, the rho-invariant is given
by
\[
 \rho_Y(\gamma)=\frac1{48}\sum_{g\ne1}
 \cot^2\Bigl(\frac{\theta_g}{2}\Bigr)
 \bigl(\tr\ad\gamma(g)-3\bigr).
\]
The representations $\ad\alpha$ and $\ad\beta$ factor through the
quotient $S_4$ of $O^*$, and each element of $S_4$ is the image of two
elements $\pm g$ of $O^*$. In the following table, the third column is
the sum of $\cot^2(\theta_g/2)$ over the two elements of $O^*$ lying
over an element of the given conjugacy class in $S_4$.
\[
\begin{array}{c|c|c|cc}
\text{class in }S_4&\text{size}&
\sum\cot^2(\theta_g/2)&
\tr\ad\alpha-3&\tr\ad\beta-3\\\hline
\rule{0pt}{2.6ex}(12)&6&2&-4&-4\\
(123)&8&10/3&0&-3\\
(1234)&6&6&-4&-4
\end{array}
\]
The remaining conjugacy classes in $S_4$ make no contribution, because
$\ad\alpha$ and $\ad\beta$ are trivial there. So
\[
 \rho_Y(\alpha)=\frac{-48-144}{48}=-4,
 \qquad
 \rho_Y(\beta)=\frac{-48-80-144}{48}=-\frac{17}{3}.
\]

For \textup{(c)}, recall that $H^4(BO^*;\Z)$ is cyclic of order $48$,
generated by $e=c_2(Q)$. We have $c_2(\alpha)=0$. To find $c_2(\beta)$
we restrict to subgroups. On a Sylow $2$-subgroup of $O^*$, which is a
generalized quaternion group of order $16$, the representation $\beta$
is the sum of the trivial character and a non-trivial one, so
$c_2(\beta)$ is zero modulo $16$. On a cyclic subgroup of order $3$, the
representation $\beta$ coincides with $Q$, so $c_2(\beta)$ is equal to
$e$ modulo $3$. Hence $c_2(\beta)=16e$. With the conventions of
\cite[Appendix~B]{Helle}, the Chern--Simons invariant of $Q$ is $-1/48$.
Since $\alpha$ and $\beta$ have the same determinant, it follows that
\[
 \cs(\beta)-\cs(\alpha)=-\frac{16}{48}=-\frac13\pmod\Z.
\]
In \eqref{eq:residues}, we have used the fact that if two connections on
$N^+$ are asymptotic to $\gamma$ and $\gamma'$, then the difference of
their actions is congruent to $\cs(\gamma)-\cs(\gamma')$ modulo~$\Z$.
For this, the Chern--Simons invariant is defined using the form $\zeta$
with $d\zeta=(8\pi^2)^{-1}\tr(F\wedge F)$, which is the normalization
for which an anti-self-dual connection on a closed manifold has action
$\kappa=-p_1/4$.

\section{The parity argument}\label{sec:parity}

We continue with the notation of Section~\ref{sec:moduli}. The gluing
theorem of Section~\ref{sec:analytic} leads to the following description
of the moduli space on $X_T$ when $T$ is large. We write $\B^*(X_T,P)$
for the space of irreducible connections in $P$ modulo the gauge group
$\G$, and $\tau$ for the perturbation of the equations on $X_T$, so that
$M(X_T,P)$ is the set of solutions of $F_A^++\tau(A)=0$ in
$\B^*(X_T,P)$.

\begin{proposition}\label{prop:gluing}
If $T$ is sufficiently large then, after the addition of a further small
perturbation to $\tau$, the following hold.
\begin{enumerate}
\item[\textup{(a)}] There are an open subset $U$ of $\B^*(X_T,P)$, an
oriented real two-plane bundle $E\to U$, and a smooth bundle map $\iota$
from $E$ to the bundle over $U$ whose fibre at $[A]$ is
$\Omega^+(X_T;\ad P)$, such that the space
\[
 \Sigma=\bigl\{\,([A],v) : [A]\in U,\ v\in E_{[A]},\
 F_A^++\tau(A)+\iota_A(v)=0\,\bigr\}
\]
is cut out transversely and is a compact surface, diffeomorphic to $M$.
\item[\textup{(b)}] The moduli space $M(X_T,P)$ is regular and is
contained in $U$. So $M(X_T,P)$ is the zero set of the section $s$ of
$E|_\Sigma$ given by $s([A],v)=v$, and $s$ vanishes transversely. The
number of its zeros is odd.
\end{enumerate}
\end{proposition}

The surface $\Sigma$ is a thickened moduli space, of the kind which
arises whenever a moduli space is described by a finite-dimensional
obstruction bundle. To say that it is cut out transversely means the
following. Write $\sigma(A)=F_A^++\tau(A)$. At a point $([A],v)$ of
$\Sigma$, the linearization of the equation $\sigma(A)+\iota_A(v)=0$,
together with the Coulomb gauge condition, is the operator
\begin{equation}\label{eq:augmented}
\begin{gathered}
 \mathcal{D}_{(A,v)}\colon\Omega^1(X_T;\ad P)\oplus E_{[A]}
 \longrightarrow\Omega^0(X_T;\ad P)\oplus\Omega^+(X_T;\ad P),\\
 (a,u)\longmapsto\bigl(d_A^*a,\ (d\sigma)_A(a)+(\partial_a\iota)(v)
 +\iota_A(u)\bigr),
\end{gathered}
\end{equation}
and we require this operator to be surjective. Its kernel is then the
tangent space to $\Sigma$ at $([A],v)$.

The last statement in part \textup{(b)} holds because the number of
points in the moduli space, counted with signs, is the Donaldson
invariant \eqref{eq:odd}. On the other hand, the number of zeros of a
transverse section of $E|_\Sigma$ is given, modulo~$2$, by the second
Stiefel--Whitney class. So Proposition~\ref{prop:gluing} has the
following consequence, in which $[\Sigma]$ is the fundamental class
with coefficients $\F_2$:
\begin{equation}\label{eq:count}
 \bigl\langle w_2(E),[\Sigma]\bigr\rangle=1.
\end{equation}

Because $\G/\{\pm1\}$ acts freely on the irreducible connections, there
is a universal $SO(3)$ bundle over $\B^*(X_T,P)\times X_T$. Its
restriction to $\Sigma\times X_T$ carries a family of connections
parametrized by $\Sigma$. So the operators
\[
 D_A=d_A^*\oplus d_A^+\colon\Omega^1(X_T;\ad P)\longrightarrow
 \Omega^0(X_T;\ad P)\oplus\Omega^+(X_T;\ad P),
\]
for $[A]$ in $\Sigma$, form a family of elliptic operators over
$\Sigma$, which has an index $\ind D$ in $KO(\Sigma)$.

\begin{lemma}\label{lem:index}
In $KO(\Sigma)$, we have
\begin{equation}\label{eq:ko}
 [T\Sigma]-[E|_\Sigma]=\ind D.
\end{equation}
\end{lemma}

\begin{proof}
The operators $\mathcal{D}_{(A,v)}$ in \eqref{eq:augmented} form a
family of surjective Fredholm operators over $\Sigma$, and the kernels
form the bundle $T\Sigma$. So the index of this family is $[T\Sigma]$.
On the other hand, $\mathcal{D}_{(A,v)}$ differs from the operator
$(a,u)\mapsto D_Aa$ by terms which are compact: the derivative of the
perturbation $\tau$ is compact, and the terms involving $\iota$ have
finite rank. The index of the family $(a,u)\mapsto D_Aa$ is $\ind
D+[E|_\Sigma]$.
\end{proof}

\begin{proposition}\label{prop:ksp}
Let $X$ be a K3 surface with any Riemannian metric, let $B$ be a compact
space, and let $\mathbf{P}\to B\times X$ be an $SO(3)$ bundle carrying a
family of connections on $X$ parametrized by $B$. Then the index of the
family of operators $D_A=d_A^*\oplus d_A^+$ lies in the image of the map
$KSp(B)\to KO(B)$. In particular, its first and second Stiefel--Whitney
classes are zero.
\end{proposition}

\begin{proof}
The index of the family does not depend on the Riemannian metric, so we
may suppose that the metric is hyperk\"ahler. The spin bundles $S^+$ and
$S^-$ of $X$ are quaternionic line bundles: we regard their fibres as
right $\HH$-modules, and Clifford multiplication by one-forms and the
Dirac operator are then $\HH$-linear. For the hyperk\"ahler metric, the
bundle $S^+$ is flat and trivial. Let $\phi$ be a parallel section of
$S^+$ of unit length. Clifford multiplication on $\phi$ gives
isomorphisms of real vector bundles
\[
 \Lambda^1\longrightarrow S^-,\qquad
 \Lambda^0\oplus\Lambda^+\longrightarrow S^+,
\]
and because $\phi$ is parallel, these isomorphisms carry the operator
$d^*\oplus d^+$ to the Dirac operator $\Gamma(S^-)\to\Gamma(S^+)$, up to
constant factors. In the same way, the operator $D_A$ becomes the Dirac
operator coupled to the real vector bundle $\ad P$ with the connection
$A$. This coupled Dirac operator is again $\HH$-linear. The
quaternionic structure is the same for every member of the family, so
the index of the family is the class of a virtual quaternionic vector
bundle on $B$. Finally, the real vector bundle which underlies a
quaternionic vector bundle has $w_1=0$ and $w_2=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:octahedral}]
By Proposition~\ref{prop:alternatives}, we have only to exclude the case
considered in Section~\ref{sec:moduli}, in which $Q_N$ is
$\langle-2\rangle$. In that case, let $\Sigma$ and $E$ be as in
Proposition~\ref{prop:gluing}. By Proposition~\ref{prop:ksp}, the class
$\ind D$ in \eqref{eq:ko} has $w_1=0$ and $w_2=0$, and so the
Stiefel--Whitney classes of $T\Sigma$ and $E|_\Sigma$ are equal. Because
$E$ is oriented, it follows that $\Sigma$ is orientable and that
\[
 \bigl\langle w_2(E),[\Sigma]\bigr\rangle
 =\bigl\langle w_2(T\Sigma),[\Sigma]\bigr\rangle.
\]
The right-hand side is the Euler number of $\Sigma$ modulo~$2$, which is
zero because $\Sigma$ is a closed orientable surface. This contradicts
\eqref{eq:count}. (If $M$ is empty, then $\Sigma$ is empty and
\eqref{eq:count} fails for that reason.) So $Q_W$ is isomorphic to
$-E_7$, and the values of $b^+(C)$ and $b^-(C)$ follow.
\end{proof}

\section{Regularity and gluing}\label{sec:analytic}

In this section we prove the transversality statements which were used
in the proof of Proposition~\ref{prop:moduli}, and we prove
Proposition~\ref{prop:gluing}. The methods are not new. The technique
for gluing in the presence of an obstruction, in which the equations
are first solved modulo a finite-dimensional space associated with the
small eigenvalues of the linearized operator, goes back to Taubes
\cite{TauIndef}; see also \cite{Don86} and \cite[Section~7.2]{DK}. For
manifolds with cylindrical ends, we follow \cite[Chapter~4]{Don}. Some
constants in our argument grow polynomially with the length of the
neck, while the error terms decay exponentially, and to deal with this
one needs a slice theorem in which the constants are controlled by the
lowest eigenvalue of the Laplacian $d_A^*d_A$. Results of that kind are
also due to Taubes: see \cite[Section~6]{TauFramework} and
\cite[Lemma~A.1]{TauPath}, and the account in \cite[Theorems~1.1
and~1.2]{Fee}. The small eigenvalues of Dirac-type operators on
manifolds with long necks, and the obstruction bundles to which they
give rise in families, are discussed in \cite{Nic}. The perturbations
of the equations which we use are the holonomy perturbations of
\cite{Kro}.

What is particular to the present situation is that the ends are
rational homology spheres, on which the flat connections may be
reducible. Moduli spaces of this sort are studied in detail in
\cite{ME} and \cite{DME}, and we refer to those papers at several
points.

\subsection{Perturbations and regularity}\label{subsec:perturb}

Let $V$ be an oriented Riemannian four-manifold with a cylindrical end
$[0,\infty)\times Y$, where $Y$ is a rational homology sphere, and let
$P\to V$ be an $SO(3)$ bundle, with the conventions of
Section~\ref{sec:moduli}. For a non-degenerate flat connection $\gamma$
on the end, the moduli spaces $M_\kappa(V,\gamma)$ are defined in the
standard way \cite[Chapter~4]{Don}, using Sobolev spaces $L^2_k$ with $k\ge4$
and a small exponential weight on the end. For a solution $A$, we write
$H^0_A$, $H^1_A$ and $H^2_A$ for the cohomology groups of its
deformation complex, so that $H^0_A$ is the Lie algebra of the
stabilizer of $A$ and $H^2_A$ is the cokernel of the linearized
equations. The solution is \emph{regular} if $H^2_A=0$. The elements of
$H^2_A$ are represented by self-dual forms which decay exponentially on
the end.

The equations are perturbed using holonomy perturbations, as in
\cite[Section~3]{Kro}. In place of $F_A^+=0$ we consider
\[
 \sigma(A)=F_A^++\tau(A)=0,
\]
where $\tau$ is a sum of terms of the following kind. One takes a ball
$B$ in the interior of $V$, a map $q\colon S^1\times B\to V$ with
$q(1,x)=x$, and a self-dual form $\omega$ supported in $B$. The
corresponding term is obtained from the holonomy of $A$ around the
loops $q(\cdot,x)$, for $x$ in $B$, by multiplying by $\omega$ and
projecting to $\Omega^+(V;\ad P)$. The perturbations form a Banach
space, they are supported in a compact subset of the interior of $V$,
and they are gauge-equivariant: if $A$ is compatible with a reduction
$P=\R\oplus L$, then $\tau(A)$ takes values in the summand $\R$. Their
use on manifolds with cylindrical ends, in the presence of reducible
connections, is described in \cite[Section~4]{ME} and
\cite[Section~3.2]{DME}.

In \cite{Kro}, the map $q$ is required to be a submersion. We require
more, namely that each map $q(z,\cdot)$ is an embedding of $B$. The
derivative of $\tau$ is then built from pull-backs by diffeomorphisms,
so that it and its formal adjoint are bounded on Sobolev spaces of
every order, negative orders included, which we need in the gluing
argument. The usual transversality arguments apply without change to
perturbations of this restricted kind.

A solution of the perturbed equations with action $\kappa$ satisfies
\begin{equation}\label{eq:energy}
 \kappa=c_0\bigl(\|F_A^-\|^2_{L^2}-\|F_A^+\|^2_{L^2}\bigr)
 \ge-c_0\|\tau(A)\|^2_{L^2},
\end{equation}
where $c_0$ is a positive constant which depends only on the
normalization of $\kappa$. The $L^2$ norm of $\tau(A)$ is bounded
independently of $A$, by a constant which is small when $\tau$ is
small. So for any $\varepsilon>0$, all solutions have
$\kappa>-\varepsilon$ when $\tau$ is sufficiently small.

If a solution $A$ is compatible with a reduction $P=\R\oplus L$, then
the linearization of the equations at $A$ in Coulomb gauge is the sum
of a \emph{tangential} operator, which acts on ordinary one-forms, and
a \emph{normal} operator $D^\nu_A$, which acts on one-forms with values
in $L$ and is complex-linear. The circle in the stabilizer of $A$ acts
on $L$ with weight one.

\begin{lemma}\label{lem:normal}
Suppose that $H_1(V;\Z)=0$ and $b^+(V)=0$. Let $\alpha$ be a flat
connection on the end with $H^1(Y;\ad\alpha)=0$ whose stabilizer is a
circle. Let $P=\R\oplus L$ be a reduction of $P$ which is compatible
with $\alpha$ on the end, for which $c_1(L)$ is non-zero in
$H^2(V;\Q)$ and for which the normal operators have complex index
$-1$. Then for all sufficiently small perturbations $\tau$, there is
exactly one solution $A_0$ compatible with this reduction, up to gauge.
For a residual set of small perturbations, the normal operator
$D^\nu_{A_0}$ is injective, so that
\[
 H^1_{A_0}=0,\qquad H^2_{A_0}\cong\C,
\]
and the irreducible solutions in the moduli spaces $M_\kappa(V,\gamma)$
are regular, for all $\gamma$ and for all $\kappa$ below any given
bound.
\end{lemma}

\begin{proof}
When $\tau=0$, the solutions compatible with the reduction are the
anti-self-dual connections in $L$ with curvature in $L^2$, and there is
exactly one of these up to gauge, because $b^+(V)=0$ and
$H_1(V;\Z)=0$. The tangential operator at this solution has kernel
$H^1(V;\R)=0$, and its cokernel consists only of the constants. So the
solution persists when $\tau$ is small, by the implicit function
theorem. No others appear, because solutions in a line bundle cannot
bubble and cannot lose action on the end; compare
\cite[Section~4.4]{ME}.

The normal operators $D^\nu_\tau$ at these solutions are complex
Fredholm operators of index $-1$. Among such operators, those whose
kernel has complex dimension $j$ form a submanifold of real codimension
$2j(j+1)$, whose normal space at an operator with kernel $K$ and
cokernel $H$ is $\operatorname{Hom}_\C(K,H)$. Let $K$ and $H$ be the
kernel and cokernel of $D^\nu_0$. It is enough to show that the
derivative of $\tau\mapsto D^\nu_\tau$ at $\tau=0$ maps onto
$\operatorname{Hom}_\C(K,H)$. For surjectivity onto a
finite-dimensional space is an open condition, so the map
$\tau\mapsto D^\nu_\tau$ is then transverse to all these submanifolds
for $\tau$ near zero, and by the Sard--Smale theorem $D^\nu_\tau$ is
injective for a residual set of small $\tau$. The surjectivity is
proved by the argument which is used in \cite[Section~4.6]{ME} and
\cite[Section~3.5]{DME} to obtain transversality in the directions
normal to the reducible connections. A non-zero element of $K$ is
detected by
the derivative of the holonomy around some loop in a compact subset of
$V$, because the flat line bundle $L|_Y$ has no parallel sections. A
non-zero element of $H$ cannot vanish on an open set. And the only
constraint on the derivative of a holonomy perturbation in the
directions normal to the reducible connections is equivariance under
the circle, which for a real-linear map from $K$ to $H$ is the same as
complex-linearity. The perturbations can be taken to vanish to first
order at $A_0$ along the reducible locus, so that $A_0$ does not move.

The regularity of the irreducible solutions for generic $\tau$ is
proved as in \cite[Sections~3 and~5]{Kro}; see also
\cite[Section~4.6]{ME}.
\end{proof}

\begin{lemma}\label{lem:complement}
Suppose that $H_1(V;\Z)=0$ and $b^+(V)>0$, and that $w_2(P)$ is
non-zero on the end. Then for a residual set of small perturbations
$\tau$, the moduli spaces $M_\kappa(V,\gamma)$ contain no reducible
solutions and are regular, for all $\gamma$ and for all $\kappa$ below
any given bound.
\end{lemma}

\begin{proof}
Since $H^1(V;\F_2)=0$, every reducible connection is compatible with a
reduction $P=\R\oplus L$. The class $c_1(L)$ reduces modulo~$2$ to
$w_2(P)$, so it is non-zero on the end; and it is non-zero in
$H^2(V;\Q)$, because $H^2(V;\Z)$ has no torsion. The solutions
compatible with such a reduction are the zeros of a Fredholm section of
index $b_1(V)-b^+(V)$, which is negative, so for generic $\tau$ there
are none; compare \cite[Section~4.4]{ME}. The regularity of the
irreducible solutions is proved as before.
\end{proof}

These lemmas supply what was needed in the proof of
Proposition~\ref{prop:moduli}. Lemma~\ref{lem:normal} applies to the
manifold $N^+$ of Section~\ref{sec:moduli}, with the reduction for
which $c_1(L)=z$: the formal dimension $-3$ of $M_{1/8}(N,\alpha)$ is
the sum of $-1$, from the stabilizer, and twice the complex index of
the normal operator. Lemma~\ref{lem:complement} applies to $C^+$, where
$b_1-b^+=-3$. The lower bound for the action comes from
\eqref{eq:energy}, with $\varepsilon=5/24$.

\subsection{The gluing theorem}\label{subsec:gluing}

Let $X$ be a closed, oriented four-manifold, decomposed as $N\cup_Y C$
along a rational homology sphere $Y$, and let $P\to X$ be an $SO(3)$
bundle, with the same conventions as before. We form $N^+$, $C^+$ and
$X_T$ as in Section~\ref{subsec:moduli}. We fix holonomy perturbations
on $N^+$ and $C^+$, and we use their sum on $X_T$. Let $\alpha$ be a
flat connection on $P|_Y$ with $H^1(Y;\ad\alpha)=0$ whose stabilizer
$\Gamma_\alpha$ is a circle. We make the following hypotheses.
\begin{enumerate}
\item[(i)] $A_0$ is a reducible solution on $N^+$, asymptotic to
$\alpha$, with $H^1_{A_0}=0$. The space $H=H^2_{A_0}$ is isomorphic to
$\C$, and the stabilizer $\Gamma_{A_0}$, which is a circle, acts on it
with weight one.
\item[(ii)] $M$ is a compact two-manifold which is a union of
components of the moduli space of solutions on $C^+$ asymptotic to
$\alpha$. It consists of irreducible, regular solutions.
\item[(iii)] If $T_i$ is a sequence tending to infinity, and $[A_i]$
belongs to $M(X_{T_i},P)$, then after passing to a subsequence there is
a point $[B]$ in $M$ such that the connections $A_i$ converge to $A_0$
on compact subsets of $N^+$ and to $B$ on compact subsets of $C^+$,
without loss of action.
\end{enumerate}
Restriction to the end identifies $\Gamma_{A_0}$ with $\Gamma_\alpha$.
Let $\widetilde M\to M$ be the moduli space of solutions framed at
infinity, which is a principal $\Gamma_\alpha$-bundle over $M$, and let
\[
 E_0=\widetilde M\times_{\Gamma_\alpha}H
\]
be the associated complex line bundle.

\begin{theorem}\label{thm:gluing}
Suppose that hypotheses \textup{(i)--(iii)} hold. Then there are
constants $T_0$ and $K$ such that the following is true for all $T\ge
T_0$. Let $\nu$ be a holonomy perturbation on $X_T$, supported in the
complement of the neck, whose norm is at most $e^{-KT}$. Then
assertion~\textup{(a)} of Proposition~\ref{prop:gluing} holds for the
equations on $X_T$ defined by $\tau+\nu$, with a diffeomorphism
$M\to\Sigma$ which is covered by an isomorphism of oriented bundles
$E_0\to E|_\Sigma$; and the moduli space $M(X_T,P)$ is contained in
$U$. For a residual set of such $\nu$, the moduli space $M(X_T,P)$ is
regular.
\end{theorem}

\begin{remark}\label{rem:parameter}
The gluing parameter for the pair $(A_0,B)$ is an element of
$\Gamma_\alpha$. Because $\Gamma_{A_0}$ maps isomorphically to
$\Gamma_\alpha$, the gluing parameter is absorbed by the action of
$\Gamma_{A_0}$, which is why $\Sigma$ is a copy of $M$ rather than of
$\widetilde M$. In the situation of Remark~\ref{rem:O2}, there is a
second way to identify the two copies of $\ad\alpha$ over the neck,
using the non-identity component of $O(2)$. The bundle which results is
not $P$: its second Stiefel--Whitney class differs from $w_2(P)$ by the
image of the non-zero element of $H^1(Y;\F_2)$ under the coboundary map
to $H^2(X;\F_2)$, and this image is not zero because $H^1(N;\F_2)$ and
$H^1(C;\F_2)$ are zero.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:gluing}}

We first take $\nu=0$.

\subsubsection*{Approximate solutions}

Because $\alpha$ is non-degenerate, the connection $A_0$ approaches
$\alpha$ exponentially on the end of $N^+$, and so do the solutions $B$
representing the points $m$ of $M$ on the end of $C^+$, uniformly in
$m$. We use cut-off functions to make $A_0$ and $B$ equal to $\alpha$
at distance greater than $T$ along the ends, and we join the results
across the neck of $X_T$. This requires an identification of the two
copies of $\alpha$. The possible identifications form a copy of
$\Gamma_\alpha$, and because $\Gamma_{A_0}$ maps onto $\Gamma_\alpha$,
they all give gauge-equivalent connections. So we obtain connections
$A_T(m)$, whose gauge-equivalence classes depend only on $m$, with
\begin{equation}\label{eq:preglue}
 \|\sigma(A_T(m))\|_{L^2_{k-1}}\le Ce^{-\lambda T},
\end{equation}
and with similar bounds for the derivatives with respect to $m$. Here
and below, $C$, $\lambda$ and $q$ denote positive constants which are
independent of $T$ and $m$. The manifolds $X_T$ have uniformly bounded
geometry, so the constants in the Sobolev and elliptic estimates do not
depend on $T$.

In the same way, the self-dual forms on $N^+$ which represent the
elements of $H$ can be cut off and transferred to $X_T$. The result
depends on the identification, through the action of $\Gamma_{A_0}$ on
$H$, and we obtain linear maps
\[
 \iota_m\colon(E_0)_m\longrightarrow\Omega^+(X_T;\ad P).
\]

\subsubsection*{The linearized equations}

Let $\delta_m\colon\Omega^1(X_T;\ad P)\to\Omega^+(X_T;\ad P)$ be the
derivative of $\sigma$ at $A_T(m)$.

\begin{lemma}\label{lem:spectral}
There is a constant $c>0$ such that, for all $m$ and all sufficiently
large $T$, the operator $\delta_m\delta_m^*$ has exactly two
eigenvalues in the interval $[0,Ce^{-\lambda T}]$, counted with
multiplicity, and no other spectrum in $[0,c]$. If $\Pi_m$ is the
projection onto the span of the two eigenvectors, then
$\Pi_m\circ\iota_m$ is an isomorphism from $(E_0)_m$ to the image of
$\Pi_m$.
\end{lemma}

\begin{proof}
The forms $\iota_m(v)$ are annihilated by $\delta_m^*$ up to an error
of size $Ce^{-\lambda T}$, which accounts for two small eigenvalues and
for the last statement. If the lemma were false, there would be
self-dual forms $u_i$ on $X_{T_i}$, with $T_i\to\infty$, which have
$L^2$ norm $1$, are orthogonal to the image of $\iota_{m_i}$, and have
$\delta_{m_i}^*u_i\to0$ in $L^2$. On the neck, where $A_T(m)$ is the
pull-back of $\alpha$, we identify self-dual forms with time-dependent
one-forms on $Y$ by $\eta\mapsto dt\wedge\eta+*_Y\eta$, and
$\delta\delta^*$ becomes the operator
\begin{equation}\label{eq:neckoperator}
 \tfrac12\bigl(-\partial_t^2+\Delta_\alpha\bigr),
\end{equation}
where $\Delta_\alpha$ is the Hodge Laplacian on $\Omega^1(Y;\ad\alpha)$.
This Laplacian is bounded below by a positive constant, because
$H^1(Y;\ad\alpha)=0$, so the $L^2$ norm of $u_i$ cannot escape into the
neck. A subsequence therefore converges on compact subsets of $N^+$ and
$C^+$ to $L^2$ solutions of the adjoint equations, not both zero. But
the limit on $C^+$ is zero, because the points of $M$ are regular, and
the limit on $N^+$ is an element of $H$ which is orthogonal to $H$.
\end{proof}

The space $H^0(Y;\ad\alpha)$, which is not zero, does not enter in
\eqref{eq:neckoperator}. It does affect the Laplacian $d_A^*d_A$ on
zero-forms, and so the Coulomb gauge condition. For $A=A_T(m)$, and for
connections $A$ whose $L^2_k$ distance from $A_T(m)$ is at most
$T^{-q}$, we have
\begin{equation}\label{eq:scalar}
 \|\xi\|_{L^2}\le CT\,\|d_A\xi\|_{L^2},\qquad
 \xi\in\Omega^0(X_T;\ad P).
\end{equation}
This is obtained from a Poincar\'e inequality on a compact subset of
$C$, where the connections representing the points of $M$ are
irreducible, by integrating along the neck. So $d_A^*d_A$ has an
inverse $G_A$, whose norms as an operator between Sobolev spaces are
bounded by powers of $T$, and $P_A=1-d_AG_Ad_A^*$ is the projection
onto the kernel of $d_A^*$. The powers of $T$ do no harm, because they
multiply terms which are exponentially small. For example, if
$A=A_T(m)$ and $R_m$ denotes the operator $\xi\mapsto[\sigma(A),\xi]$,
then the gauge-invariance of $\sigma$ gives $\delta_md_A=R_m$, and so
\begin{equation}\label{eq:coulomb}
 \delta_mP_A\delta_m^*=\delta_m\delta_m^*-R_mG_AR_m^*,
\end{equation}
where the last term has norm at most $CT^qe^{-2\lambda T}$, by
\eqref{eq:preglue}. With Lemma~\ref{lem:spectral}, this shows that
$(1-\Pi_m)\delta_m$ has a right inverse $S_m$ whose image lies in the
kernel of $d_A^*$ and whose norm, as an operator from $L^2_{k-1}$ to
$L^2_k$, is at most $CT^q$.

\subsubsection*{The thickened moduli space}

For $m$ in $M$, consider the equation
\begin{equation}\label{eq:stabilized}
 \sigma\bigl(A_T(m)+a\bigr)+\iota_m(v)=0
\end{equation}
for a one-form $a$ in the image of $S_m$ and an element $v$ of
$(E_0)_m$. Its linearization at $(a,v)=(0,0)$ is the map
$(a,v)\mapsto\delta_ma+\iota_m(v)$, which is invertible, with an
inverse of norm at most $CT^q$: this follows from the properties of
$S_m$ and from Lemma~\ref{lem:spectral}. The left-hand side of
\eqref{eq:stabilized} is of size $Ce^{-\lambda T}$ at $(0,0)$, and the
non-linear terms are quadratic, with constants bounded by powers of
$T$. So by the contraction mapping theorem, there is a $Q$ such that,
for large $T$, the equation has a unique solution $(a_m,v_m)$ with
\begin{equation}\label{eq:ball}
 \|a\|_{L^2_k}+|v|\le T^{-Q}.
\end{equation}
The solution depends smoothly on $m$.

The map $m\mapsto[A_T(m)]$ embeds $M$ in $\B^*(X_T,P)$, and up to an
exponentially small error, the image of $S_m$ is a complement in the
Coulomb slice at $A_T(m)$ to the tangent space of the embedded surface.
So the connections $A_T(m)+a$, with $a$ in the image of $S_m$ and
$\|a\|_{L^2_k}<T^{-Q}$, represent the points of an open neighborhood
$U$ of the surface, each point once. This is an application of the
slice theorem, in a form in which the size of the neighborhood is
controlled by the lowest eigenvalue of $d_A^*d_A$, for which we have
the bound \eqref{eq:scalar}; compare \cite[Section~6]{TauFramework}
and \cite[Theorem~1.2]{Fee}. We define $E\to U$ and the map
$\iota$ of Proposition~\ref{prop:gluing} by pulling back $E_0$ and the
maps $\iota_m$ by the projection $U\to M$. Then $\Sigma$ is the set of
points $([A_T(m)+a_m],v_m)$. It is a copy of $M$, it is cut out
transversely, and the section $s$ is $m\mapsto v_m$.

\subsubsection*{The moduli space is contained in $U$}

We must show that, when $T$ is large, every element of $M(X_T,P)$ is
represented by a connection $A_T(m)+a$, with $a$ in the image of $S_m$
and satisfying \eqref{eq:ball}. For then $(a,0)$ is a solution of
\eqref{eq:stabilized}, and it coincides with $(a_m,v_m)$ by uniqueness.
Hypothesis (iii) does not give this directly, because the radius
$T^{-Q}$ in \eqref{eq:ball} shrinks with $T$.

Let $[A_i]$ be elements of $M(X_{T_i},P)$, with $T_i\to\infty$, which
converge to $A_0$ and $B$ as in hypothesis (iii). Since no action is
lost, $A_i$ is close to $\alpha$ on the neck; and since $\alpha$ is
non-degenerate, the difference $a=A_i-\alpha$, in a suitable gauge,
decays exponentially from both ends of the neck
\cite[Chapter~4]{Don}:
\begin{equation}\label{eq:decay}
 \|a(t)\|_{L^2_k(Y)}\le C
 \bigl(e^{-\lambda(t+T_i)}+e^{-\lambda(T_i-t)}\bigr),\qquad |t|\le
 T_i.
\end{equation}
Cutting $A_i$ at $t=0$ and extending the two halves by $\alpha$, we
obtain connections on $N^+$ and $C^+$ at which $\sigma$ is of size
$Ce^{-\lambda T_i}$ in the weighted norms. The linearized operator at
$A_0$ is injective with closed range, because $H^1_{A_0}=0$, and the
points of the compact space $M$ are regular. So these two connections
lie within distance $Ce^{-\lambda T_i}$ of $A_0$ and of a solution
representing a point $m_i$ of $M$. It follows that, after a gauge
transformation, $A_i$ lies within distance $CT_i^qe^{-\lambda T_i}$ of
$A_{T_i}(m_i)$, and this is much smaller than $T_i^{-Q}$ when $i$ is
large.

\subsubsection*{The additional perturbation}

If $\tau$ is replaced by $\tau+\nu$, where the norm of $\nu$ is at most
$e^{-KT}$ and $K$ is large, then \eqref{eq:preglue} still holds and the
argument is unchanged. For a residual set of such $\nu$, the moduli
space $M(X_T,P)$ is regular: perturbations supported in the complement
of the neck are sufficient for this, because an element of the cokernel
which vanishes there is zero, by unique continuation. This completes
the proof of Theorem~\ref{thm:gluing}.

\subsection{Proof of Proposition~\ref{prop:gluing}}

In the situation of Section~\ref{sec:moduli}, the stabilizer of
$\alpha$ is a circle, and hypotheses (i), (ii) and (iii) are the three
parts of Proposition~\ref{prop:moduli}. So Theorem~\ref{thm:gluing}
applies. It gives part \textup{(a)} of Proposition~\ref{prop:gluing}
and the inclusion of $M(X_T,P)$ in $U$. For a generic choice of the
additional perturbation, the moduli space $M(X_T,P)$ is regular, and
its points are then the transverse zeros of the section $s$. For a
generic choice it is also the case that there are no reducible
solutions in $P$, and that the moduli spaces for the bundles with
smaller action, whose formal dimensions are $-8$ or less, are empty.
The moduli space $M(X_T,P)$ is then compact, and the number of its
points, counted with signs, is the Donaldson invariant \eqref{eq:odd},
which is odd.

\section{The cases \texorpdfstring{$D_5$, $D_6$ and $D_7$}{D5, D6 and
D7}}\label{sec:dihedral}

Let $n$ be $5$, $6$ or $7$, and write $Y_n$ for $Y_{D_n}$. This manifold
is the quotient of $S^3$ by the binary dihedral group
\[
 \Gamma_m=\langle\, a,b\mid a^{2m}=1,\ b^2=a^m,\ bab^{-1}=a^{-1}
 \,\rangle,\qquad m=n-2,
\]
which has order $4m$. The group $H_1(Y_n;\Z)$ is $\Z/4$ when $n$ is odd
and $\Z/2\oplus\Z/2$ when $n$ is even. In this section we prove the
following.

\begin{proposition}\label{prop:dihedral}
Let $n$ be $5$, $6$ or $7$, and let $N$ be a negative-definite
submanifold of a K3 surface $X$, with oriented boundary $Y_n$ and with
$H_1(N;\Z)=0$. Then the intersection form of $N$ is not isomorphic to
$-L_n$, where
\[
 L_5=\langle4\rangle,\qquad L_6=A_1\oplus A_1,\qquad L_7=A_3.
\]
\end{proposition}

The proof follows Sections~\ref{sec:moduli}--\ref{sec:analytic} closely,
and we shall concentrate on the points at which it differs. Suppose
then that $X=N\cup_{Y_n}C$, where $Q_N$ is isomorphic to $-L_n$ and
$H_1(N;\Z)=0$.

\subsection{The two pieces}

The relation \eqref{eq:det} holds for $N$ and for $C$, with $|H_1(Y_n;
\Z)|=4$ on the left. If $H_1(C;\Z)$ were non-zero, it would have order
$2$ and $Q_C$ would be unimodular. But $Q_C$ is even, and its signature
is $n-20$, which is not divisible by $8$. So $H_1(C;\Z)=0$. As in
Section~\ref{sec:moduli}, we then have
\begin{equation}\label{eq:chisig-dihedral}
 \chi(N)+\sigma(N)=1,\qquad b^+(C)=3,\qquad \chi(C)+\sigma(C)=7.
\end{equation}
Because the first homology groups of $N$ and $C$ are zero, the lattices
$H_2(N;\Z)$ and $H_2(C;\Z)$ are primitive sublattices of $H_2(X;\Z)$,
each the orthogonal complement of the other, and the restriction map
$H^2(X;\Z)\to H^2(N;\Z)$ is surjective.

\subsection{The bundle}

We identify $H^2(N;\Z)$ with the dual lattice $L_n^*$, so that the
square of a class $c$ in $H^2(N;\Z)$ is $-|c|^2$, where $|c|^2$ denotes
the norm in $L_n^*$. We choose a class $w_N$ in $H^2(N;\Z)$ as follows.
When $n=5$, it is a generator of $\langle4\rangle^*$. When $n=6$, it is
$z_1$, where $z_1$ and $z_2$ are the basis of $L_6^*$ dual to the basis
of roots. When $n=7$, we use the standard model of $A_3$ as the lattice
of vectors in $\Z^4$ with coordinate sum zero, and we take
$w_N=\omega_1$, where
\[
 \omega_i=e_i-\tfrac14(e_1+e_2+e_3+e_4).
\]
In each case $|w_N|^2=(n-4)/4$, and
\begin{equation}\label{eq:shortest}
 \text{the only elements of $w_N+2L_n^*$ of norm $(n-4)/4$ are $\pm
 w_N$.}
\end{equation}
This is clear when $n$ is $5$ or $6$. When $n=7$, the vectors of norm
$3/4$ in $A_3^*$ are the eight vectors $\pm\omega_i$, and for $i\ne j$
the vectors $(\omega_i-\omega_j)/2$ and $(\omega_i+\omega_j)/2$ have
norms $1/2$ and $1/4$, so they do not belong to $A_3^*$.

\begin{lemma}\label{lem:w}
There is a class $w$ in $H^2(X;\Z)$ with $w|_N=w_N$ and $w^2=-6$.
\end{lemma}

\begin{proof}
Let $\Lambda=H_2(C;\Z)$. It is an even, indefinite lattice of rank
$26-n$, and its discriminant form is the negative of that of
$H_2(N;\Z)$. When $n$ is odd, the discriminant group is cyclic of order
$4$, and the discriminant form takes the value $1/4$ or $3/4$ on a
generator. When $n=6$, it takes the values $1/2$, $1/2$ and $1$ on the
three non-zero elements. In neither case is there a non-zero isotropic
element. By Meyer's theorem, $\Lambda$ contains a primitive vector $u$
with $u^2=0$. Let $d$ be the positive generator of the ideal $u\cdot
\Lambda$ in $\Z$. Then $u/d$ represents an isotropic element of the
discriminant group, which is non-zero if $d>1$. So $d=1$, and there is
a vector $v$ in $\Lambda$ with $u\cdot v=1$. After adding a multiple of
$u$ to $v$, we may suppose that $v^2=0$, so that $u$ and $v$ span a
hyperbolic plane in $\Lambda$.

Now let $w_0$ be any class in $H^2(X;\Z)$ which restricts to $w_N$. If
we identify $H^2(X;\Z)$ with $H_2(X;\Z)$, then the classes which
restrict to zero on $N$ are the elements of $\Lambda$. So we may
subtract a combination of $u$ and $v$ from $w_0$ to make it orthogonal
to both, without changing its restriction to $N$. The square of $w_0$
is even, and the class
\[
 w=w_0+u-\tfrac12(6+w_0^2)\,v
\]
has the required properties.
\end{proof}

Let $P$ be the adjoint bundle of the $U(2)$ bundle $\mathcal{E}$ with
$c_1(\mathcal{E})=w$ and $c_2(\mathcal{E})=0$. As in
Section~\ref{sec:moduli}, we have $\kappa=3/2$, the moduli space
$M(X,P)$ has formal dimension zero, and the Donaldson invariant is $\pm
1$.

\subsection{Flat connections}

The group $H^2(Y_n;\Z)$ is the group of characters of $\Gamma_m$, which
has four elements. Let $\delta$ be the character with
\[
 \delta(a)=1,\qquad\delta(b)=-1,
\]
and let $\chi$ be the character which corresponds to the restriction of
$w$ to $Y_n$. When $n$ is odd, the class $w_N$ generates
$L_n^*/L_n\cong\Z/4$, so $\chi$ has order four and $\chi^2=\delta$.
When $n=6$, the character $\chi$ is not trivial and is not $\delta$,
because its self-linking number is non-zero, whereas $\delta$
corresponds to the non-zero element of $D_6^*/D_6$ which has
self-linking number zero. In all three cases, therefore,
\[
 \chi(a)=-1,
\]
and the four characters of $\Gamma_m$ are $1$, $\delta$, $\chi$ and
$\delta\chi$.

\begin{lemma}\label{lem:dihedral-flat}
\textup{(a)} Up to conjugacy, there are two homomorphisms $\Gamma_m\to
U(2)$ with determinant $\chi$. They are
\[
 \alpha_0=1\oplus\chi,\qquad\alpha_1=\delta\oplus\delta\chi.
\]

\textup{(b)} The rho-invariants of the corresponding flat connections
are
\[
 \rho_{Y_n}(\alpha_0)=\rho_{Y_n}(\alpha_1)=-m.
\]
\end{lemma}

\begin{proof}
The irreducible two-dimensional representations of $\Gamma_m$ are the
representations $\rho_j$, for $1\le j\le m-1$, given by
\[
 \rho_j(a)=\begin{pmatrix}e^{\pi ij/m}&0\\0&e^{-\pi
 ij/m}\end{pmatrix},
 \qquad
 \rho_j(b)=\begin{pmatrix}0&(-1)^j\\1&0\end{pmatrix}.
\]
See \cite[Appendix~A.2]{Helle}. The determinant of $\rho_j$ is $1$ or
$\delta$, according as $j$ is odd or even, and is never $\chi$. A
reducible representation with determinant $\chi$ is the sum of two
characters whose product is $\chi$, and there are two such pairs. This
proves \textup{(a)}.

For \textup{(b)}, we use the formula for the rho-invariant from
Section~\ref{subsec:boundary}, with $4m$ in place of $48$. For both
$\alpha_0$ and $\alpha_1$, the character of the adjoint representation
is $1+\chi+\overline\chi$. So the contribution of $a^j$ is zero when
$j$ is even, and when $j$ is odd it is $-4\cot^2(\pi j/2m)$. Each of
the $2m$ elements $ba^j$ has $\theta=\pi/2$, and the sum of
$\tr\ad\alpha_i-3$ over these elements is $-4m$. Since
\[
 \sum_{\substack{0<j<2m\\ j\text{ odd}}}\cot^2\Bigl(\frac{\pi
 j}{2m}\Bigr)=m^2-m,
\]
we obtain $\rho_{Y_n}(\alpha_i)=\bigl(-4(m^2-m)-4m\bigr)/4m=-m$.
\end{proof}

The flat connections $\alpha_0$ and $\alpha_1$ have the same adjoint
representation, but they are not equivalent under the gauge group $\G$
of determinant-one automorphisms, and we shall see that they are
distinguished by the action. Both are reducible and non-degenerate.
Their stabilizers in $\G/\{\pm1\}$ are circles, because the characters
$1$ and $\chi$ are distinct. (When $n=6$, the holonomy group of
$\ad\alpha_0$ has order two, and Remarks~\ref{rem:O2}
and~\ref{rem:parameter} apply. When $n$ is odd, the holonomy group
contains a rotation of order four, and its centralizer in $SO(3)$ is
already a circle.)

\subsection{The moduli spaces}

Since $\alpha_0$ and $\alpha_1$ are both reducible, the residues of the
action can be found from reducible connections on $N$. A decomposition
of $\mathcal{E}|_N$ as $L_1\oplus L_2$ is determined by the class
$c=c_1(L_1)-c_1(L_2)$, which lies in $w_N+2H^2(N;\Z)$. For each such
$c$ there is a reducible anti-self-dual connection on $N^+$, unique up
to gauge; the classes $c$ and $-c$ give the same connection. Its action
is $|c|^2/4$, and its limit on the end is the sum of the two characters
which are the restrictions to $Y_n$ of $c_1(L_1)=(w_N+c)/2$ and
$c_1(L_2)=(w_N-c)/2$. Let
\[
 \kappa_0=\frac{n-4}{16}.
\]
For $c=w_N$, the action is $\kappa_0$ and the limit is $1\oplus
\chi=\alpha_0$. By \eqref{eq:shortest}, this is the only reducible
connection with action $\kappa_0$, and we call it $A_0$. Reducible
connections with limit $\alpha_1$ are obtained by taking $c$ as in the
following table, in which $\omega_2=e_1+e_2-\frac12(e_1+e_2+e_3+e_4)$.
\[
\begin{array}{c|ccc}
 n&5&6&7\\\hline
 \rule{0pt}{2.6ex}c&3w_N&z_1+2z_2&\omega_1-2\omega_2\\
 |c|^2/4&9/16&5/8&11/16
\end{array}
\]
In each case, the classes $(w_N\pm c)/2$ restrict to $\delta$ and
$\delta\chi$ on $Y_n$, and the action is $\kappa_0+1/2$. So
\begin{equation}\label{eq:dihedral-residues}
 \kappa\equiv\kappa_0\ \text{ on } M_\kappa(N,\alpha_0),
 \qquad
 \kappa\equiv\kappa_0+\frac12\ \text{ on } M_\kappa(N,\alpha_1)
 \pmod\Z.
\end{equation}
From \eqref{eq:aps}, \eqref{eq:chisig-dihedral} and
Lemma~\ref{lem:dihedral-flat}, we obtain the following table, which
takes the place of \eqref{eq:table}.
\begin{equation}\label{eq:dihedral-table}
\begin{array}{c|cr|cr}
\gamma&\kappa_N&d_N&\kappa_C&d_C\\\hline
\rule{0pt}{2.6ex}\alpha_0&\kappa_0&-3&3/2-\kappa_0&2\\
\alpha_1&\kappa_0+1/2&1&1-\kappa_0&-2\\
\alpha_0&\kappa_0+1&5&1/2-\kappa_0&-6
\end{array}
\end{equation}

Lemma~\ref{lem:normal} applies to $N^+$, with the reduction for which
$c=w_N$, and Lemma~\ref{lem:complement} applies to $C^+$. We choose the
perturbations so small that all solutions have $\kappa>-\kappa_0$,
which by \eqref{eq:dihedral-residues} implies that $\kappa\ge0$. The
three parts of Proposition~\ref{prop:moduli} then hold, with the
following changes. In \textup{(a)}, the moduli space is
$M_{\kappa_0}(N,\alpha_0)$. In \textup{(b)}, the moduli spaces on
$C^+$ in the second and third rows of \eqref{eq:dihedral-table} are
empty, and the compact two-manifold is
\[
 M=M_{3/2-\kappa_0}(C,\alpha_0).
\]
The proofs are the same. For the compactness of $M$ and for part
\textup{(c)}, we note that an anti-self-dual connection on $\R\times
Y_n$ which runs between $\alpha_0$ and $\alpha_1$ has action at least
$1/2$, while a bubble, or a non-trivial anti-self-dual connection on
the cylinder with the same limit at both ends, has action at least $1$.
So the only moduli spaces on $C^+$ which could arise from weak limits
are the ones in the table.

The hypotheses of Theorem~\ref{thm:gluing} are therefore satisfied, and
Proposition~\ref{prop:gluing} holds in the present situation. The
argument of Section~\ref{sec:parity} then gives a contradiction, as
before, and Proposition~\ref{prop:dihedral} is proved.

\section{The remaining cases}\label{sec:ade}

In this section we complete the proof of Theorem~\ref{thm:main}.
Throughout, $R$ is a connected subdiagram of the Dynkin diagram $E_8$,
and $N$ is a submanifold of a K3 surface $X$ which satisfies the
hypotheses of the theorem: it is negative definite, its oriented
boundary is $Y_R$, and $H_1(N;\Z)=0$. We write $C$ for the closure of
the complement of $N$ in $X$.

\begin{proposition}\label{prop:reduction}
The group $H_2(N;\Z)$ is free, and $H_3(N;\Z)$ is zero. The
intersection form $Q_N$ either is isomorphic to $-R$, or is one of the
four forms listed in \eqref{eq:four-cases}. The group $H_1(C;\Z)$ is
zero, except possibly when $R=A_7$, in which case it is either zero or
$\Z/2$.
\end{proposition}

\begin{proof}
The complement $C$ is connected, and both $N$ and $C$ are spin. As in
the proof of Proposition~\ref{prop:alternatives}, for $V=N$ or $C$ the
group $H_2(V;\Z)$ is free, the group $H_1(V;\Z)$ is finite, and
\begin{equation}\label{eq:ade-det}
 |H_1(Y_R;\Z)|=|\det Q_V|\,|H_1(V;\Z)|^2.
\end{equation}
The boundary map $H_4(X;\Z)\to H_3(Y_R;\Z)$ in the Mayer--Vietoris
sequence is an isomorphism, so $H_3(N;\Z)$ and $H_3(C;\Z)$ are zero.
From \eqref{eq:ade-det} we see that $L=-Q_N$ is an even,
positive-definite lattice whose determinant is $|H_1(Y_R;\Z)|=\det R$.
Let $r$ be its rank.

\subsubsection*{Correction terms}

The spin$^c$ structures on $Y_R$ are indexed by the elements $\lambda$
of $R^*/R$, in such a way that the spin structures correspond to the
elements with $2\lambda=0$, and the formula of
\cite[Corollary~1.5]{OSPlumbing} for the boundary of a
negative-definite plumbing gives
\begin{equation}\label{eq:ade-d}
 d(Y_R,\spinc_\lambda)=\frac{\rk R}{4}-\min_{v\in R}|\lambda+v|^2.
\end{equation}
From the minimal norms of the cosets of the root lattices in their
duals, we obtain the correction terms of the spin structures:
\begin{equation}\label{eq:ade-spin-d}
\begin{array}{c|l}
 R&d(Y_R,\spinc),\ \spinc\text{ spin}\\\hline
 \rule{0pt}{2.6ex}A_n,\ n\text{ even}&n/4\\
 A_n,\ n\text{ odd}&n/4,\ -1/4\\
 D_n,\ n\text{ odd}&n/4,\ n/4-1\\
 D_n,\ n\text{ even}&n/4,\ n/4-1,\ 0,\ 0\\
 E_6&3/2\\
 E_7&7/4,\ 1/4\\
 E_8&2
\end{array}
\end{equation}
(For $D_n$ the four cosets have minimal norms $0$, $1$, $n/4$ and
$n/4$, and the last two have order two only when $n$ is even. For
$A_n$ the coset corresponding to $j\in\Z/(n+1)$ has minimal norm
$j(n+1-j)/(n+1)$, and it has order two when $j=(n+1)/2$.)

Let $\spinc$ be the spin structure which $Y_R$ inherits from $N$. Then
\begin{equation}\label{eq:ade-rank}
 r\le4\,d(Y_R,\spinc),\qquad r\equiv4\,d(Y_R,\spinc)\pmod 8.
\end{equation}
The inequality is \cite[Theorem~9.6]{OS}, and the congruence follows
from the grading shift of the map which the punctured manifold $N$
induces on $HF^\infty$. If $r=0$, then $N$ is a rational homology ball
and $d(Y_R,\spinc)=0$.

\subsubsection*{The diagrams $E_6$, $E_7$ and $E_8$}

From \eqref{eq:ade-spin-d} and \eqref{eq:ade-rank}, the rank $r$ is $6$
for $E_6$, it is $1$ or $7$ for $E_7$, and it is $0$ or $8$ for $E_8$.
In the last case, $r=0$ is excluded because the correction term is not
zero, and $L$ is an even unimodular lattice of rank $8$, so it is
isomorphic to $E_8$. For $E_6$, the discriminant form of $L$ is the
negative of the discriminant form of $A_2$. So $L\oplus A_2$ has an
even unimodular overlattice, which is isomorphic to $E_8$, and $L$ is
the orthogonal complement of a sublattice $A_2$ in $E_8$, which is
$E_6$. The case of $E_7$ was treated in
Proposition~\ref{prop:alternatives}.

\subsubsection*{The diagrams $D_n$}

The determinant of $L$ is $4$, by \eqref{eq:ade-det} and the
hypothesis that $H_1(N;\Z)$ is zero, so $r$ is not zero. (For $D_4$ and
$D_6$, the correction terms alone do not exclude $r=0$.) From
\eqref{eq:ade-spin-d} and \eqref{eq:ade-rank}, we then have $r=4$ for
$D_4$, and
\[
 r\in\{1,5\},\qquad r\in\{2,6\},\qquad r\in\{3,7\}
\]
for $D_5$, $D_6$ and $D_7$ respectively. An even positive-definite
lattice of determinant $4$ is $\langle4\rangle$ if its rank is $1$, and
is $A_1\oplus A_1$ if its rank is $2$. When $r\ge3$, the discriminant
form of $L$ is determined by the linking form of $Y_R$ and the value of
$r$ modulo~$8$, through Milgram's formula, and it is the negative of
the discriminant form of the lattice $L'$ in the following table.
\[
\begin{array}{c|ccccc}
 r&3&4&5&6&7\\\hline
 \rule{0pt}{2.6ex}L'&D_5&D_4&A_3&A_1\oplus A_1&\langle4\rangle\\
 L&A_3&D_4&D_5&D_6&D_7
\end{array}
\]
So $L\oplus L'$ has an even unimodular overlattice, isomorphic to
$E_8$, in which $L$ is the orthogonal complement of $L'$. The Weyl
group of $E_8$ acts transitively on the sublattices of $E_8$ of each of
the types $A_3$, $D_4$ and $D_5$, on the pairs of orthogonal roots, and
on the vectors of norm $4$. So the complement can be computed in the
standard model, in which $E_8$ consists of the vectors $x$ in
$\Z^8\cup(\Z+\tfrac12)^8$ with $\sum x_i$ even. A sublattice $D_k$ in
the first $k$ coordinates, where $D_3=A_3$, has complement $D_{8-k}$
in the remaining coordinates. The orthogonal roots $e_1-e_2$ and
$e_1+e_2$ have complement $D_6$, and the vector $2e_1$ has complement
$D_7$. This gives the last row of the table.

\subsubsection*{The diagrams $A_n$}

When $n$ is odd, the spin structure with correction term $-1/4$ cannot
be the one inherited from $N$. So $d(Y_R,\spinc)=n/4$, and from
\eqref{eq:ade-rank} and the fact that $n\le7$ we obtain $r=n$. To
identify the lattice, let $V$ be the disk bundle over the two-sphere
with Euler number $-(n+1)$. Its boundary is $-Y_{A_n}$, so we can form
the closed manifold $Z=N\cup V$. It is negative definite and has
$H_1(Z;\Z)=0$, so by Donaldson's theorem its intersection form is
diagonalizable. Changing the sign, we identify $H_2(Z;\Z)$ with the
standard lattice $\Z^{n+1}$. Let $v\in\Z^{n+1}$ be the class of the
zero section of $V$, so that $|v|^2=n+1$. The vector $v$ is primitive,
because the quotient of $H_2(Z;\Z)$ by $H_2(V;\Z)$ is a subgroup of
$H_2(N,Y_{A_n};\Z)$, which is free. The lattice $L$ is contained in the
orthogonal complement of $v$, and it is equal to it because the two
have the same rank and determinant.

Because $v$ is primitive, the reduction of $v^\perp$ modulo~$2$ is the
kernel of the linear form $u\mapsto v\cdot u$ on $(\Z/2)^{n+1}$. Because
$v^\perp$ is even, the linear form $u\mapsto|u|^2$, which is not zero,
vanishes on this kernel. So the two linear forms are equal, which means
that every coordinate of $v$ is odd. Since $|v|^2=n+1$, every coordinate is $\pm
1$, and $v^\perp$ is isomorphic to $A_n$.

\subsubsection*{The complement}

By \eqref{eq:ade-det}, the group $H_1(C;\Z)$ is zero when $|H_1(Y_R;
\Z)|$ is square-free. When $|H_1(Y_R;\Z)|=4$, which is the case for
$A_3$ and for $D_n$, the group $H_1(C;\Z)$ could only have order $2$,
and $Q_C$ would then be even and unimodular. But the signature of
$Q_C$ is $r-16$, with $1\le r\le7$, and this is not divisible by $8$.
In the remaining case, $R=A_7$, the relation \eqref{eq:ade-det} allows
$H_1(C;\Z)$ to have order $1$ or $2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:reduction}, either $Q_N$ is isomorphic to $-R$
or we are in one of the four cases of \eqref{eq:four-cases}. The first
of these is excluded by Theorem~\ref{thm:octahedral}, in which $N$ is
the piece called $W$, and the other three are excluded by
Proposition~\ref{prop:dihedral}.
\end{proof}

For $R=D_5$ and $R=D_7$, as for $R=E_7$, the hypotheses of
Theorem~\ref{thm:main} can be removed.

\begin{theorem}\label{thm:dihedral}
Let $n$ be $5$ or $7$, and suppose that $Y_n=Y_{D_n}$ is smoothly
embedded in a K3 surface $X$. Then $Y_n$ separates $X$ into two pieces,
$X=W\cup_{Y_n}C$, where $W$ has oriented boundary $Y_n$ and is negative
definite. The groups $H_1(W;\Z)$ and $H_1(C;\Z)$ are zero, and the
intersection form of $W$ is isomorphic to $-D_n$.
\end{theorem}

\begin{proof}
As in the proof of Proposition~\ref{prop:alternatives}, the manifold
$Y_n$ is an $L$-space, and one of the two pieces, $W$, is negative
definite. By \eqref{eq:ade-spin-d}, the correction terms of the two
spin structures on $Y_n$ are $n/4$ and $n/4-1$. Both are positive, so
the inequality of \cite[Theorem~9.6]{OS} shows that the oriented
boundary of $W$ is $Y_n$ and that $b_2(W)\le n$. By
\eqref{eq:ade-det}, the group $H_1(W;\Z)$ has order $1$ or $2$. If the
order were $2$, then $Q_W$ would be even and unimodular, and its rank
would be divisible by $8$. The rank is at most $7$, so $W$ would be a
rational homology ball. The correction term of the spin structure
inherited from $W$ would then be zero, which it is not. So
$H_1(W;\Z)=0$, and Theorem~\ref{thm:main} shows that $Q_W$ is
isomorphic to $-D_n$. The group $H_1(C;\Z)$ is zero by
Proposition~\ref{prop:reduction}.
\end{proof}

\end{document}